\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Zero crossings of the Hermite-type eigenvectors of the discrete Fourier transform}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\sgp}{$+$}
\newcommand{\sgm}{$-$}
\newcommand{\sgz}{$\cdot$}

\title[Zero crossings of eigenvectors of the DFT]{Zero crossings of the Hermite-type eigenvectors\\ of the discrete Fourier transform}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
The $n$th Hermite function is an eigenfunction of the Fourier transform and has exactly $n$ zeros. In 2015 Kuznetsov
constructed an orthonormal basis $T_0,\dots,T_{N-1}$ of $\RR^N$ that consists of eigenvectors of the discrete Fourier
transform and imitates the Hermite functions. Kuznetsov and Kwa\'snicki characterized it by an uncertainty principle:
$T_n$ has the eigenvalue $(-i)^n$, except for the last vector if $N$ is even, and $T_n(k)=0$ for $|k|>(N+n+2)/4$.
Kuznetsov conjectured that $T_n$ has exactly $n$ zero crossings. We prove this for all $N$ and $n$. The proof is
elementary. An even vector $T_n$ is a polynomial in $\cos(2\pi k/N)$, and for odd vectors there is a factor
$\sin(2\pi k/N)$. For half of the vectors the degree of the polynomial allows one zero too many, and the sign of the
eigenvalue excludes this zero by parity. The lower bound follows from orthogonality. The same argument shows that the
zeros of the trigonometric polynomials that interpolate $T_n$ and $T_{n+2}$ interlace. For $T_n$ and $T_{n+1}$ this is
not always true, for instance not for $N=20$ and $n=17$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Hermite functions and the discrete Fourier transform}

The Hermite functions $\psi_0$, $\psi_1$, $\psi_2$, \dots\ form an orthonormal basis of the space $L_2(\RR)$. They diagonalize
the Fourier transform: the function $\psi_n$ is an eigenfunction with the eigenvalue $(-i)^n$. Their zeros follow the same order. The function
$\psi_n$ has exactly $n$ zeros, all of them simple, and between two neighboring zeros of $\psi_{n+1}$ there is exactly
one zero of $\psi_n$.

Let $N\ge2$, $\omega=2\pi/N$ and $I_N=\{k\in\ZZ:-N/2<k\le N/2\}$. The discrete Fourier transform $F$ maps a vector
$a=(a(k))_{k\in I_N}$ to the vector
\[
  (Fa)(l)=\frac1{\sqrt N}\sum_{k\in I_N}e^{-i\omega kl}\,a(k)\qquad(l\in I_N).
\]
It is a unitary map with $F^4=1$, so its eigenvalues are among the numbers $1$, $-i$, $-1$, $i$. For $N\ge4$ at least one
of them is a multiple eigenvalue. Hence an orthonormal basis of eigenvectors is not unique, and one has to look for a
basis that can take the place of the Hermite functions. The discrete fractional Fourier transform of signal processing is
defined with such a basis, and it depends on the basis and on the order of its vectors \cite{CKO}.

Many constructions use a matrix that commutes with $F$ and is tridiagonal, or tridiagonal except for two entries in the
corners. The first matrices of this kind were found by Dickinson and Steiglitz \cite{DS} and by Gr\"unbaum \cite{Gr}.
Candan, Kutay and Ozaktas \cite[Section III-C]{CKO} order the eigenvectors of the matrix of Dickinson and Steiglitz by the
number of their zero crossings, which they find with Sturm's theory for tridiagonal matrices.

\subsection{The minimal Hermite-type basis}

In 2015 Kuznetsov \cite{Ku}, following work of Kong \cite{Kong}, introduced a basis of another kind. Its vectors are
obtained from explicit products by the Gram-Schmidt process. Later Kuznetsov and Kwa\'snicki characterized the basis as
follows.

\begin{theorem}[Kuznetsov and Kwa\'snicki {\cite[Theorem 1.3]{KK}}]\label{thm:KK}
For every $N\ge2$ there are vectors $T_0,T_1,\dots,T_{N-1}\in\RR^N$ with the following properties, and they are unique up
to their signs.
\begin{enumerate}
\item[(i)] $FT_n=(-i)^nT_n$ for $0\le n\le N-2$, and $T_{N-1}$ is an eigenvector of $F$ as well.
\item[(ii)] The vectors $T_0,T_1,\dots,T_{N-1}$ form an orthonormal basis of $\RR^N$.
\item[(iii)] $T_n(k)=0$ for all $k\in I_N$ with $|k|>\fl{(N+n+2)/4}$.
\end{enumerate}
\end{theorem}

The theorem is a counterpart of a characterization of the Hermite functions by Hardy's uncertainty principle
\cite[Theorem 1.1]{KK}. The $T_n$ are called the minimal Hermite-type basis. For $N=4L+1$ they are, up to their signs, the
vectors of \cite[Definition 1]{Ku}, and for the other $N$ they are described in the appendix of \cite{Ku}. They satisfy a
three-term recurrence \cite[Theorem 1.6]{KK}, and for fixed $n$ and $N\to\infty$ the vector $T_n$, with the right sign,
approaches the rescaled Hermite function $\psi_n$ \cite[Theorem 1.7]{KK}.

The multiplicities of the four eigenvalues determine the eigenvalue of the last vector. It is $(-i)^{N-1}$ if $N$ is odd,
and $(-i)^N$ if $N$ is even \cite[Section 1]{KK}. So for even $N$ the last vector behaves as if its number were $N$. As in
\cite{KK} we write $T_N=T_{N-1}$ for even $N$. Let
\[
  J_N=\{0,1,\dots,N-1\}\ \text{ if $N$ is odd},\qquad J_N=\{0,1,\dots,N-2,N\}\ \text{ if $N$ is even}.
\]
Then the $T_n$ with $n\in J_N$ are all vectors of the basis, (iii) holds for all $n\in J_N$, and
\begin{equation}\label{eq:eigen}
  FT_n=(-i)^nT_n\qquad(n\in J_N).
\end{equation}

\subsection{The question and the results}

A \emph{zero crossing} of a vector $a\in\RR^N$ is a pair $(i,j)$ of elements of $I_N$ with $i<j$ and $a(i)a(j)<0$, such that
$a(k)=0$ for all $k$ with $i<k<j$ \cite[Section 2.1]{Ku}. In other words, we delete all zeros from the sequence
$(a(k))_{k\in I_N}$ and count the changes of sign.

\begin{conjecture}[Kuznetsov {\cite[Conjecture 2]{Ku}}]\label{conj:Ku}
For $0\le n\le N-1$ the vector $T_n$ has exactly $n$ zero crossings.
\end{conjecture}

In \cite{Ku} this is stated for $N=4L+1$, and it is based on computations with high precision for many values of $N$. (The
numbers of statements in \cite{Ku} and \cite{KK} are those of the arXiv versions.) The convergence to $\psi_n$ does not
answer the question. It concerns fixed $n$ and large $N$, and even then it says nothing about the signs of the many entries
that are smaller than the error. Sturm's theory for tridiagonal matrices does not apply directly either. If the entries
next to the diagonal are not $0$, then the last entry of an eigenvector of such a matrix is not $0$, whereas most of the
vectors $T_n$ vanish near the ends of $I_N$ by (iii).

\begin{theorem}\label{thm:main}
Conjecture~\ref{conj:Ku} is true for every $N\ge2$: the vector $T_n$ has exactly $n$ zero crossings for $0\le n\le N-1$.
\end{theorem}

Table~\ref{tab:signs} shows the signs for $N=9$ and $N=8$. In \cite[Section III-C]{CKO} the crossings are counted around the
circle, so that a change of sign from the last entry to the first one counts as well. We shall see that this number is $n$ for
even $n\in J_N$ and $n+1$ for odd $n$. In particular, it is $N$ for the last vector if $N$ is even.

\begin{table}[ht]
\centering
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l*{9}{c}@{}}
\toprule
$k$ & $-4$ & $-3$ & $-2$ & $-1$ & $0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
$T_0$ & \sgz & \sgz & \sgp & \sgp & \sgp & \sgp & \sgp & \sgz & \sgz\\
$T_1$ & \sgz & \sgm & \sgm & \sgm & \sgz & \sgp & \sgp & \sgp & \sgz\\
$T_2$ & \sgz & \sgp & \sgp & \sgp & \sgm & \sgp & \sgp & \sgp & \sgz\\
$T_3$ & \sgz & \sgm & \sgm & \sgp & \sgz & \sgm & \sgp & \sgp & \sgz\\
$T_4$ & \sgz & \sgp & \sgm & \sgm & \sgp & \sgm & \sgm & \sgp & \sgz\\
$T_5$ & \sgm & \sgm & \sgp & \sgm & \sgz & \sgp & \sgm & \sgp & \sgp\\
$T_6$ & \sgp & \sgp & \sgm & \sgp & \sgm & \sgp & \sgm & \sgp & \sgp\\
$T_7$ & \sgm & \sgp & \sgm & \sgp & \sgz & \sgm & \sgp & \sgm & \sgp\\
$T_8$ & \sgp & \sgm & \sgp & \sgm & \sgp & \sgm & \sgp & \sgm & \sgp\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{@{}l*{8}{c}@{}}
\toprule
$k$ & $-3$ & $-2$ & $-1$ & $0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
$T_0$ & \sgz & \sgp & \sgp & \sgp & \sgp & \sgp & \sgz & \sgz\\
$T_1$ & \sgz & \sgm & \sgm & \sgz & \sgp & \sgp & \sgz & \sgz\\
$T_2$ & \sgp & \sgp & \sgp & \sgm & \sgp & \sgp & \sgp & \sgz\\
$T_3$ & \sgm & \sgm & \sgp & \sgz & \sgm & \sgp & \sgp & \sgz\\
$T_4$ & \sgp & \sgp & \sgm & \sgp & \sgm & \sgp & \sgp & \sgz\\
$T_5$ & \sgm & \sgp & \sgm & \sgz & \sgp & \sgm & \sgp & \sgz\\
$T_6$ & \sgp & \sgm & \sgp & \sgm & \sgp & \sgm & \sgp & \sgp\\
$T_7$ & \sgm & \sgp & \sgm & \sgp & \sgm & \sgp & \sgm & \sgp\\
\bottomrule
\end{tabular}
\medskip
\caption{The signs of $T_n(k)$ for $N=9$ and for $N=8$. A dot stands for $0$. The sign of $T_n$ is chosen so that the last
entry different from $0$ is positive. For $N=8$ the last vector $T_7$ is also denoted by $T_8$.}
\label{tab:signs}
\end{table}

The vectors $T_n$ extend to functions on the real line. For $n\in J_N$ and real $x$ let
\begin{equation}\label{eq:real}
  T_n(x)=\frac1{\sqrt N}\,\operatorname{Re}\sum_{l\in I_N}i^n\,T_n(l)\,e^{-i\omega lx}.
\end{equation}
By \eqref{eq:eigen} the value at an integer $x\in I_N$ is the entry $T_n(x)$ of the vector. So this function is the
interpolation of the vector by a trigonometric polynomial.

\begin{theorem}\label{thm:zeros}
Let $n\in J_N$ and $r=\fl{(N+n+2)/4}$.
\begin{enumerate}
\item[(a)] The function $T_n(x)$ has exactly $n$ zeros in the interval $-r<x<r$, and all of them are simple.
\item[(b)] Suppose that $n+2\in J_N$ as well. Let $x_1<\dots<x_m$ be the positive zeros of $T_n(x)$ in the interval of (a).
Then the function $T_{n+2}(x)$ has $m+1$ positive zeros $y_1<\dots<y_{m+1}$ in its interval, and
\[
  0<y_1<x_1<y_2<x_2<\dots<y_m<x_m<y_{m+1}.
\]
\end{enumerate}
\end{theorem}

So the zeros of $T_n(x)$ and $T_{n+2}(x)$ interlace on each side of $0$. For $T_n(x)$ and $T_{n+1}(x)$ this is not always
true, see Section~\ref{sec:open}.

\subsection{The idea of the proof}

The proof follows a classical scheme for orthogonal systems, which goes back to Kellogg \cite{Ke} (see
\cite[Section 3]{Pi}) and belongs to the theory of oscillation matrices and kernels of Gantmacher and Krein \cite{GK}. Let
$f_0,f_1,\dots$ be orthogonal, and suppose that for every $m$ no linear combination of $f_0,\dots,f_m$ except $0$ has more
than $m$ changes of sign. Then $f_m$ has exactly $m$ of them, because otherwise a combination of $f_0,\dots,f_{m-1}$ with the
same signs as $f_m$ could not be orthogonal to $f_m$. We use this for the even vectors $T_0,T_2,T_4,\dots$ and for the odd
vectors $T_1,T_3,T_5,\dots$ separately.

The main point is the upper bound. An even vector $T_{2m}$ is a polynomial in $\cos\omega k$, whose degree is at most the
largest $r$ with $T_{2m}(r)\ne0$, because $T_{2m}$ is its own Fourier transform up to a sign. Many zeros of this
polynomial are known from (iii), and what remains is a polynomial of degree $m$ or $m+1$, depending on the parity of
$\fl{N/2}+m$. In the second case there could be one zero too many. Here the eigenvalue helps. The leading coefficient of
the polynomial has the sign of $(-1)^mT_{2m}(r)$, and this fixes the parity of the number of zeros in the interval that
matters. The other vectors of a linear combination vanish at $r$ and do not disturb the argument.

\section{Even and odd vectors}\label{sec:classes}

We regard vectors in $\RR^N$ as functions on $\ZZ$ with period $N$. Since $(F^2a)(k)=a(-k)$, an eigenvector of $F$ is an even
function if its eigenvalue is $1$ or $-1$, and an odd function if it is $i$ or $-i$. By \eqref{eq:eigen} the vector $T_n$,
$n\in J_N$, is even if $n$ is even and odd if $n$ is odd. We treat the two classes together, with the following notation.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & even class & odd class ($N\ge3$)\\
\midrule
$M$ & $\fl{N/2}$ & $\fl{(N+1)/2}$\\
$K$ & $\{0,1,\dots,M\}$ & $\{1,2,\dots,M-1\}$\\
$\kappa$ (the smallest element of $K$) & $0$ & $1$\\
$\sigma(x)$ & $1$ & $\sin\omega x$\\
$c_l(x)$ & $\cos\omega lx$ & $\sin\omega lx$\\
$\varphi_m$ & $T_{2m}$, $0\le m\le M$ & $T_{2m+1}$, $0\le m\le M-2$\\
\bottomrule
\end{tabular}
\end{center}
Going through the parities of $N$ one sees that the $\varphi_m$ are all vectors $T_n$, $n\in J_N$, of the class. (For $N=2$ there
are no odd vectors.) The functions of a class are determined by their values on $K$, because an odd function vanishes at $0$
and, if $N$ is even, at $N/2$. For two functions of the same class
\begin{equation}\label{eq:ip}
  \ip ab=\sum_{k\in I_N}a(k)b(k)=\sum_{k\in K}\nu_k\,a(k)b(k),
\end{equation}
where $\nu_k=1$ if $k=0$ or $k=N/2$, and $\nu_k=2$ otherwise. Note that $\sigma(k)>0$ for all $k\in K$.

Let $r_m=\fl{(M+m+1)/2}$. For $n=2m$ in the even class and $n=2m+1$ in the odd class we have $\fl{(N+n+2)/4}=r_m$. Hence (iii)
says that
\begin{equation}\label{eq:width}
  \varphi_m(k)=0\qquad\text{for all $k\in K$ with $k>r_m$.}
\end{equation}
The bounds for $m$ in the table give $1\le r_m\le\max K$. We shall often use that, with $m\ge1$ in the statements about $r_{m-1}$,
\begin{equation}\label{eq:w}
\begin{aligned}
  2r_m-M&=m&&\text{and}&r_{m-1}&=r_m&&\text{if $M+m$ is even,}\\
  2r_m-M&=m+1&&\text{and}&r_{m-1}&=r_m-1&&\text{if $M+m$ is odd.}
\end{aligned}
\end{equation}
The functions in \eqref{eq:real} are
\begin{equation}\label{eq:sum}
  \varphi_m(x)=\frac{(-1)^m}{\sqrt N}\sum_{l\in K,\;l\le r_m}\nu_l\,\varphi_m(l)\,c_l(x)\qquad(x\in\RR),
\end{equation}
since $\operatorname{Re}(i^{2m}e^{-i\theta})=(-1)^m\cos\theta$ and $\operatorname{Re}(i^{2m+1}e^{-i\theta})=(-1)^m\sin\theta$.

Let $X_k=\cos\omega k$. The numbers $X_k$, $k\in K$, decrease strictly as $k$ increases. For $r\in K$ with $r\ge1$ let
\[
  U_r(X)=\prod_{k\in K,\;k>r}(X-X_k).
\]
Then $U_r(X)>0$ for all $X\ge X_r$.

\begin{lemma}\label{lem:poly}
Let $r=r_m$. There is a polynomial $P_m$ of degree at most $2r-M$ with
\[
  \varphi_m(x)=\sigma(x)\,U_r(\cos\omega x)\,P_m(\cos\omega x)\qquad(x\in\RR).
\]
The coefficient of $X^{2r-M}$ in $P_m$ is a positive multiple of $(-1)^m\varphi_m(r)$.
\end{lemma}

\begin{proof}
For $l\ge1$ we have $\cos l\theta=C(\cos\theta)$ and $\sin l\theta=\sin\theta\,S(\cos\theta)$ with polynomials $C$ of degree
$l$ and $S$ of degree $l-1$, both with the leading coefficient $2^{l-1}$. So by \eqref{eq:sum} there is a polynomial $G$ with
$\varphi_m(x)=\sigma(x)G(\cos\omega x)$. Its degree is at most $d=r$ in the even class and at most $d=r-1$ in the odd class, and the
coefficient of $X^d$ is a positive multiple of $(-1)^m\varphi_m(r)$. By \eqref{eq:width} we have $G(X_k)=0$ for all $k\in K$ with
$k>r$. Since these $X_k$ are different from each other, $U_r$ divides $G$. The polynomial $U_r$ has the leading coefficient $1$,
and its degree is $M-r$ in the even class and $M-1-r$ in the odd class. So the quotient $P_m=G/U_r$ has degree at most $2r-M$, and
the coefficient of $X^{2r-M}$ in $P_m$ is the coefficient of $X^d$ in $G$.
\end{proof}

\section{The upper bound}\label{sec:upper}

For a function $f$ and a subset $K'$ of $K$ the \emph{sign changes of $f$ on $K'$} are the pairs $i<j$ of elements of $K'$ with
$f(i)f(j)<0$ such that $f(k)=0$ for all $k\in K'$ with $i<k<j$.

\begin{lemma}\label{lem:upper}
Let $f=\sum_{j=0}^mc_j\varphi_j\ne0$ with real numbers $c_0,\dots,c_m$, and let $r=r_m$. Then there is a polynomial $Q\ne0$ of degree at
most $2r-M$ with
\begin{equation}\label{eq:f}
  f(x)=\sigma(x)\,U_r(\cos\omega x)\,Q(\cos\omega x)\qquad(x\in\RR),
\end{equation}
and $Q$ has at most $m$ zeros in $(X_r,\infty)$, counted with multiplicity. For every sign change $i<j$ of $f$ on $K$ there is a
point in $(X_j,X_i)$ at which $Q$ changes its sign, and this interval is contained in $(X_r,\infty)$. In particular, $f$ has at most
$m$ sign changes on $K$.
\end{lemma}

\begin{proof}
For $j\le m$ we have $r_j\le r$, and $U_{r_j}/U_r$ is the product of the factors $X-X_k$ with $r_j<k\le r$. Let
\[
  Q=\sum_{j=0}^mc_j\,\frac{U_{r_j}}{U_r}\,P_j .
\]
Lemma~\ref{lem:poly} gives \eqref{eq:f}, and $Q\ne0$ because $f\ne0$. The degree of the summand with number $j$ is at most
$(r-r_j)+(2r_j-M)=r+r_j-M\le2r-M$.

If $M+m$ is even, then $2r-M=m$ by \eqref{eq:w}, and $Q$ has at most $m$ zeros.

Let $M+m$ be odd. Then $2r-M=m+1$, and $r_j\le r-1$ for all $j<m$. So the summands with $j<m$ have degree at most $m$, and they
are divisible by $X-X_r$. Hence the coefficient of $X^{m+1}$ in $Q$ is $c_m$ times the one in $P_m$, which is a positive multiple
of $(-1)^mc_m\varphi_m(r)$ by Lemma~\ref{lem:poly}, and $Q(X_r)=c_mP_m(X_r)$ is a positive multiple of $c_m\varphi_m(r)$, since
$\sigma(r)U_r(X_r)>0$. If $c_m\varphi_m(r)=0$, then the degree of $Q$ is at most $m$, and we are done. Otherwise the degree is $m+1$, and
the sign of $Q(X)$ for large $X$ is $(-1)^m$ times the sign of $Q(X_r)$. So the number of zeros of $Q$ in $(X_r,\infty)$, counted
with multiplicity, is even if $m$ is even and odd if $m$ is odd. Since it is at most $m+1$, it is at most $m$.

Finally let $i<j$ be a sign change of $f$ on $K$. By \eqref{eq:f} we have $f(k)=0$ for all $k\in K$ with $k>r$, so $j\le r$ and
$(X_j,X_i)\subset(X_r,\infty)$. For $k\in K$ with $k\le r$ the sign of $f(k)$ is the sign of $Q(X_k)$, because
$\sigma(k)U_r(X_k)>0$. So $Q$ has different signs at $X_j$ and $X_i$. The intervals that belong to different sign changes are
disjoint. Hence there are at most $m$ sign changes.
\end{proof}

The proof shows that $Q$ depends linearly on $(c_0,\dots,c_m)$. The lemma also says that no linear combination of the
functions $\varphi_0(x),\dots,\varphi_m(x)$ except $0$ has more than $m$ zeros with $0<x<r_m$, that is, these functions form a Chebyshev
system on this interval.

Here is a small example, the even class for $N=4$. We have $M=2$, $K=\{0,1,2\}$, $(X_0,X_1,X_2)=(1,0,-1)$, $r_0=1$ and $r_1=r_2=2$. Up
to positive factors the values of $\varphi_0,\varphi_1,\varphi_2$ on $K$ are $(2,1,0)$, $(1,-1,-1)$ and $(1,-1,3)$, and
\[
  P_0=1,\qquad P_1=X^2+X-1,\qquad P_2=3X^2-X-1 .
\]
The degree of $P_1$ is $m+1=2$. One zero of $P_1$ is $0.618\dots$, and the other one, $-1.618\dots$, lies to the left of $X_2=-1$, as it
has to be by Lemma~\ref{lem:upper}. The zeros of $P_2$ are $0.767\dots$ and $-0.434\dots$. They lie on both sides of the first zero of
$P_1$, as Theorem~\ref{thm:zeros}(b) says.

\section{The lower bound}\label{sec:lower}

\begin{lemma}\label{lem:lower}
Let $m\ge1$ and $s=r_{m-1}$. Let $f$ be a function of the class that is orthogonal to $\varphi_0,\dots,\varphi_{m-1}$ and has at most $m-1$
sign changes on $\{k\in K:k\le s\}$. Then $f(k)=0$ for all $k\in K$ with $k<s$. If $M+m$ is odd, then $f(s)=0$ as well.
\end{lemma}

\begin{proof}
We choose $m-1$ different numbers $z_1,\dots,z_{m-1}$ in $(X_s,\infty)$ that are different from all $X_k$, $k\in K$. For every sign
change $i<j$ of $f$ on $\{k\in K:k\le s\}$ we take one of them in the interval $(X_j,X_i)$. The remaining ones are taken
larger than $1$.

By Lemma~\ref{lem:upper}, with $m-1$ in the place of $m$, every linear combination $y$ of $\varphi_0,\dots,\varphi_{m-1}$ has the form
$y(x)=\sigma(x)U_s(\cos\omega x)Q(\cos\omega x)$, where $Q$ depends linearly on the $m$ coefficients. The equations
$Q(z_1)=\dots=Q(z_{m-1})=0$ are $m-1$ linear conditions on these coefficients. So they are satisfied by some $y\ne0$, which we fix. By
the lemma, $Q$ has at most $m-1$ zeros in $(X_s,\infty)$, counted with multiplicity. Therefore $z_1,\dots,z_{m-1}$ are all its zeros
there, and they are simple. So $Q$ changes its sign at these points and nowhere else in $(X_s,\infty)$, we have $Q(X_k)\ne0$ for all
$k\in K$ with $k<s$, and $Q(X_s)$ is $0$ or has the sign that $Q$ has immediately to the right of $X_s$. By the choice of the $z_i$ this
means that the products $Q(X_k)f(k)$, $k\in K$, $k\le s$, do not have different signs: they are all nonnegative or all nonpositive. For
these $k$ the sign of $y(k)$ is the sign of $Q(X_k)$, and $y(k)=0$ for $k\in K$ with $k>s$. So in
\[
  0=\ip yf=\sum_{k\in K}\nu_k\,y(k)f(k)
\]
all terms of the sum have the same sign or are $0$; see \eqref{eq:ip} for the formula. Hence all of them are $0$. For $k<s$ we have $y(k)\ne0$, and so
$f(k)=0$.

If $M+m$ is odd, then $M+(m-1)$ is even, and the degree of $Q$ is at most $2s-M=m-1$ by \eqref{eq:w}. In this case
$z_1,\dots,z_{m-1}$ are all zeros of $Q$. So $Q(X_s)\ne0$, $y(s)\ne0$ and $f(s)=0$.
\end{proof}

\begin{proposition}\label{prop:exact}
In both classes $\varphi_m$ has exactly $m$ sign changes on $K$. If $m\ge1$, then it has exactly $m$ sign changes on
$\{k\in K:k\le r_{m-1}\}$ as well.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:upper} there are at most $m$ sign changes on $K$, and hence also at most $m$ on the smaller set. For $m=0$ this is
all. Let $m\ge1$, $s=r_{m-1}$ and $r=r_m$, and suppose that $\varphi_m$ has at most $m-1$ sign changes on $\{k\in K:k\le s\}$. Since $\varphi_m$ is
orthogonal to $\varphi_0,\dots,\varphi_{m-1}$, Lemma~\ref{lem:lower} applies. By \eqref{eq:w} we have $s=r$ if $M+m$ is even and $s=r-1$ if $M+m$
is odd. So in both cases $\varphi_m(k)=0$ for all $k\in K$ with $k<r$. With \eqref{eq:width} it follows that $\varphi_m(k)=0$ for all $k\in K$
except possibly $k=r$, and $\varphi_m(r)\ne0$ because $\varphi_m\ne0$.

We have $\kappa<r$. This is clear in the even class. In the odd class $1\le m\le M-2$ gives $M\ge3$ and $r\ge2$. So $\varphi_m(\kappa)=0$. But
by \eqref{eq:sum}
\[
  \varphi_m(\kappa)=\frac{(-1)^m}{\sqrt N}\,\nu_r\,\varphi_m(r)\,c_r(\kappa),
\]
where $c_r(\kappa)$ is $\cos0=1$ in the even class and $\sin\omega r>0$ in the odd class, since $0<r<N/2$ there. This is a
contradiction.
\end{proof}

\section{Counting on the whole index set}\label{sec:count}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $T_n$ be a vector of the basis with $n\in J_N$. For $n=N$ we have to show that there are $N-1$ zero crossings, and for the other
$n$ that there are $n$.

\emph{Odd $n=2m+1$.} The vector has $m$ sign changes on $K$ and by symmetry $m$ sign changes on $-K$. It vanishes at $0$ and, if $N$ is
even, at $N/2$. The two entries different from $0$ that are closest to $0$ on both sides have opposite signs, and this gives one more
zero crossing. Together these are $2m+1=n$.

\emph{Even $n=2m$, odd $N$.} Now $I_N=\{-M,\dots,M\}$. There are $m$ sign changes on $\{0,\dots,M\}$ and $m$ on $\{-M,\dots,0\}$. If
$T_n(0)=0$, there is no zero crossing from the negative to the positive side, because the vector is even. So there are $2m=n$ zero
crossings.

\emph{Even $n=2m$, even $N$.} Now $N=2M$ and $I_N=\{-M+1,\dots,M\}$. As before, the number of zero crossings is the number of sign
changes on $\{0,\dots,M\}$, which is $m$, plus the number of sign changes on $\{0,\dots,M-1\}$. If $m\le M-2$, then $r_m\le M-1$ and
$T_n(M)=0$, so the second number is $m$ as well. If $m=M-1$, then $r_{m-1}=M-1$ for $m\ge1$, and the second number is $m$ by
Proposition~\ref{prop:exact}. For $m=0$ it is $0$ in any case. So in these cases we have $2m=n$ zero crossings. There remains the last
vector, for which $n=N$ and $m=M$. It has $M$ sign changes on the $M+1$ elements of $K$. So its entries on $K$ are all different
from $0$ and have alternating signs, and there are $M-1$ sign changes on $\{0,\dots,M-1\}$. The sum is $2M-1=N-1$.
\end{proof}

If we count around the circle, we have $m$ changes of sign on each of the two halves. For odd $n$ there is one more at $0$ and one more
at the opposite side. So the number is $2m=n$ for even $n\in J_N$, and $2m+2=n+1$ for odd $n$.

\section{The zeros of the interpolating functions}\label{sec:zeros}

\begin{proof}[Proof of Theorem~\ref{thm:zeros}(a)]
Let $T_n=\varphi_m$ and $r=r_m$. By Lemma~\ref{lem:upper} for $f=\varphi_m$, where $Q=P_m$, and by Proposition~\ref{prop:exact} the polynomial $P_m$
has at most $m$ zeros in $(X_r,\infty)$, counted with multiplicity, and at least one in each of $m$ disjoint intervals contained in
$(X_r,X_\kappa)$. So it has exactly $m$ zeros in $(X_r,\infty)$. They are simple and lie in $(X_r,X_\kappa)$.

The map $x\mapsto\cos\omega x$ is a decreasing bijection from $(0,r)$ to $(X_r,1)$ and has no critical point there. Moreover
$\sigma(x)U_r(\cos\omega x)>0$ for $0<x<r$. So by Lemma~\ref{lem:poly} the function $\varphi_m(x)$ has exactly $m$ zeros in $(0,r)$, all of them
simple, and by symmetry the same is true for $(-r,0)$. At $x=0$ we have $U_r(1)P_m(1)\ne0$. So in the even class $\varphi_m(0)\ne0$, and in the
odd class $\varphi_m(x)$ has a simple zero at $0$, as $\sin\omega x$ does. Altogether these are $n$ zeros.
\end{proof}

An entry $T_n(k)$ with $|k|<r$ can be $0$ also for $k\ne0$. For instance $T_2(1)=T_2(-1)=0$ if $N=12$. (In this case $T_2$ is a multiple of
$a-Fa$ with $a(k)=(X_k-X_5)(X_k-X_6)$, and $a(1)=(Fa)(1)$.) The proof of (a) shows that then $T_n(k-1)$ and $T_n(k+1)$ are different from
$0$ and have opposite signs, because each of the $m$ intervals contains only one zero.

For the proof of (b) let $m\ge0$ be such that $\varphi_{m+1}$ exists in the class, that is, $m+1\le M-2\kappa$, and let $r=r_{m+1}$. For real
numbers $\alpha$ and $\beta$, not both $0$, let $f=\alpha \varphi_m+\beta \varphi_{m+1}$. By Lemma~\ref{lem:upper}, with $m+1$ in the place of $m$, and its
proof we have $f(x)=\sigma(x)U_r(\cos\omega x)Q(\cos\omega x)$ with
\begin{equation}\label{eq:r}
  Q=\alpha R+\beta P_{m+1},\qquad R=\frac{U_{r_m}}{U_r}\,P_m .
\end{equation}

\begin{lemma}\label{lem:simple}
All zeros of the polynomial $Q$ in \eqref{eq:r} that lie in $(X_r,\infty)$ are simple.
\end{lemma}

\begin{proof}
Suppose that $Q$ has a zero $\xi>X_r$ of multiplicity $\mu\ge2$. By Lemma~\ref{lem:upper} the number of zeros of $Q$ in $(X_r,\infty)$,
counted with multiplicity, is at most $m+1$. This has two consequences. First, $m\ge1$, and $Q$ has at most $m$ different zeros in
$(X_r,\infty)$. Second, $Q$ changes its sign at most at $m-1$ points of $(X_r,\infty)$: for $\mu=2$ it does not change its sign at $\xi$, and
for $\mu\ge3$ there are at most $m-2$ zeros besides $\xi$. By Lemma~\ref{lem:upper} the function $f$ has at most $m-1$ sign changes on $K$.

Let $s=r_{m-1}$. Since $f$ is orthogonal to $\varphi_0,\dots,\varphi_{m-1}$, Lemma~\ref{lem:lower} says that $f(k)=0$ for all $k\in K$ with $k<s$, and also
for $k=s$ if $M+m$ is odd. The number of these $k$ is $s-\kappa=(M+m)/2-\kappa$ if $M+m$ is even, and $s+1-\kappa=(M+m+1)/2-\kappa$ if $M+m$ is
odd. Because of $M\ge m+1+2\kappa$ it is larger than $m$. From $r=\fl{(M+m)/2}+1=s+1$ we get $k<r$, so $X_k>X_r$ and $Q(X_k)=0$ for all
these $k$. Thus $Q$ has more than $m$ different zeros in $(X_r,\infty)$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zeros}(b)]
Let $T_n=\varphi_m$, so that $T_{n+2}=\varphi_{m+1}$, and let $P=P_{m+1}$. The function $W=R'P-RP'$ has no zero in $(X_r,\infty)$. Indeed, if
$W(\xi)=0$, then there are $\alpha$ and $\beta$, not both $0$, with $\alpha R(\xi)+\beta P(\xi)=0$ and $\alpha R'(\xi)+\beta P'(\xi)=0$. So
$\alpha R+\beta P$ has a multiple zero at $\xi$, in contradiction to Lemma~\ref{lem:simple}. Hence $W$ has a constant sign on $(X_r,\infty)$.

By the proof of (a) the polynomial $P$ has exactly $m+1$ zeros $\eta_1>\eta_2>\dots>\eta_{m+1}$ in $(X_r,\infty)$. They are simple, so the signs
of $P'(\eta_1),P'(\eta_2),\dots$ alternate. Since $W(\eta_i)=-R(\eta_i)P'(\eta_i)$, the signs of $R(\eta_1),R(\eta_2),\dots$ alternate as well. So $R$
has a zero $\xi_i$ in each of the $m$ intervals $(\eta_{i+1},\eta_i)$.

It remains to see that $\xi_1,\dots,\xi_m$ belong to the zeros $x_1,\dots,x_m$ of $T_n(x)$, that is, that they are the $m$ zeros of $P_m$ in
$(X_{r_m},\infty)$. If $M+m$ is odd, then $r_m=r$ and $R=P_m$, and this is clear. If $M+m$ is even, then $r_m=r-1$ and $R=(X-X_r)P_m$, and the
degree of $P_m$ is at most $m$ by \eqref{eq:w}. So $P_m$ has no zeros besides the $m$ zeros in $(X_{r_m},\infty)$, and each $\xi_i>X_r$ is a zero
of $P_m$.

The numbers $x_i$ and $y_i$ are given by $\cos\omega x_i=\xi_i$ and $\cos\omega y_i=\eta_i$. So $\eta_1>\xi_1>\eta_2>\dots>\xi_m>\eta_{m+1}$ is the
claim.
\end{proof}

\subsection*{A question of uniqueness}

In \cite[Section 2.1]{Ku} it is also asked whether the basis is determined by the lengths of its vectors, which are given by the
numbers $\fl{(N+n+2)/4}$, together with the numbers of zero crossings. Without orthogonality the answer is no. Let $n\in J_N$ with
$4\le n<N$, and let $\varepsilon\ne0$ be small. The vector $T_n+\varepsilon T_{n-4}$ is an eigenvector for the same eigenvalue as $T_n$, it
vanishes at the same places near the ends of $I_N$, and it has $n$ zero crossings as well. In fact, by Lemma~\ref{lem:upper} it does not have
more sign changes on $K$ than $T_n$, and it does not have fewer, because small changes of a vector cannot destroy a change of sign. If
the vectors are orthogonal and have the right eigenvalues, then the basis is determined by Theorem~\ref{thm:KK}, and the numbers of zero
crossings are not needed.

\section{Programs}\label{sec:programs}

Two Python programs accompany this paper as ancillary files. They need no other packages and run for less than a minute each. The proofs
do not use them.

The program \file{verify.py} constructs vectors with the properties (i), (ii) and (iii) of Theorem~\ref{thm:KK} for $2\le N\le40$. It
calculates with intervals and about $200$ digits, and it uses a sign only if it is certain. It finds exactly $n$ zero crossings for each of
the $819$ vectors, and the order of the zeros of $T_n(x)$ and $T_{n+2}(x)$, and of $T_n(x)$ and $T_{n+1}(x)$.

The program \file{second\_check.py} shares no code with the first one. It computes the vectors for $N\le48$ with the three-term recurrence of
\cite[Theorem 1.6]{KK} and $130$ digits, without bounds for the errors, and counts the zero crossings again. For $N\le26$ it tests the
steps of the proof: Lemma~\ref{lem:poly}, Lemma~\ref{lem:upper} with prescribed zeros, Lemma~\ref{lem:lower} with random vectors, and the function
$W$ from the proof of Theorem~\ref{thm:zeros}(b).

\section{Open questions}\label{sec:open}

For the Hermite functions the zeros of $\psi_n$ and $\psi_{n+1}$ interlace. Theorem~\ref{thm:zeros}(b) is about $T_n$ and $T_{n+2}$, and our
proof says nothing about an even vector and an odd vector together. For fixed $n$ and large $N$ the zeros of $T_n(x)$ and $T_{n+1}(x)$
interlace as well. This follows from the convergence in \cite[Theorem 1.7]{KK}: every zero of $T_n(x)$ stays within a bounded distance of
the corresponding zero of $\psi_n(\sqrt\omega\,x)$, whereas the distances between the zeros of $\psi_n(\sqrt\omega\,x)$ and
$\psi_{n+1}(\sqrt\omega\,x)$ grow like $\sqrt N$. But it is not true for all $n$. According to the program \file{verify.py} the first
exception is $N=20$ and $n=17$. In this case the positive zeros of $T_{17}(x)$ and $T_{18}(x)$ are, rounded to two decimals,
\begin{gather*}
  1.11,\ 2.21,\ 3.32,\ 4.42,\ 5.52,\ 6.62,\ 7.68,\ 8.43\qquad\text{and}\\
  0.51,\ 1.52,\ 2.53,\ 3.54,\ 4.56,\ 5.58,\ 6.62,\ 7.67,\ 8.77 .
\end{gather*}
With more digits, the sixth number in the first row is $6.6174$ and the seventh number in the second row is $6.6157$. So $T_{17}(x)$ has no
zero between the sixth and the seventh positive zero of $T_{18}(x)$. For $N\le40$ the program finds $18$ exceptions among $760$ pairs, and
all of them have $n\ge N-7$.

\begin{question}
For which $N$ and $n$ do the zeros of $T_n(x)$ and $T_{n+1}(x)$ interlace? Is it true that for every $c<1$ there is an $N_0$ such that they
interlace for all $N\ge N_0$ and all $n\le cN$?
\end{question}

\subsection*{Acknowledgments}
The author thanks Mateusz Kwa\'snicki for advice on the notation.
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}